\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{question}{Question}

\newcommand{\file}[1]{\texttt{#1}}

\title[Welsh's log-concavity inequality]{Welsh's log-concavity inequality for chromatic polynomials fails for bipartite and for planar graphs}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Welsh and Brenti conjectured that the number $P(k)$ of proper colorings of a graph with $k$ colors satisfies
$P(k)^2\ge P(k-1)P(k+1)$ for all $k$. Seymour disproved this in 1997 with dense graphs of chromatic number $3$ and
$k=6$. Fadnavis obtained failures at arbitrarily large $k$, for graphs whose chromatic number grows with $k$. We show that
the inequality can fail at every integer $k\ge3$, already for graphs of chromatic number at most $3$. For $k\le2$
it always holds. For $k=3$ there is a bipartite graph with $880$ vertices and maximum degree at most $4$. Its
existence follows from a lower bound of Csikv\'ari and Lin for $P(4)$ and from the mean of $P(3)$ over a class of random
graphs, which we compute exactly. For $k=4$ a triangulated cylinder with $63$ vertices, a planar graph of maximum degree
$6$, is an example. That large pieces of the triangular lattice should be examples can be read off known growth rates.
Larger bipartite graphs of the first kind, and graphs that are not planar for $k=4$, were found shortly before in a public
repository, which the first version of this paper did not know. For
$k\ge5$ we give a short proof for Seymour's construction with two different class sizes. So no multiple of the chromatic
number is a bound from which on the inequality always holds, as Fadnavis expected. It also follows that the numbers of
partitions of the vertex set into $j$ independent sets need not be log-concave in $j$, even for planar graphs of maximum
degree $6$ and for bipartite graphs of maximum degree $4$. This gives negative answers to two questions of Brenti, Royle
and Wagner from 1994, on the maximum degree and on the genus of graphs whose sigma-polynomials have zeros that are not
real. The first of these answers can also be derived from Seymour's theorem. Their question on the density was answered by
Zhao, Liu and Li in 2003.
\end{abstract}

\maketitle

\section{Introduction}

For a finite simple graph $G$ let $P_G(q)$ be the number of proper colorings of $G$ with $q$ colors, that is, the value of the
chromatic polynomial at $q$, and let $\chi(G)$ be the chromatic number. Welsh in the early 1970s and, independently, Brenti
\cite{Brenti92} conjectured that
\begin{equation}\label{eq:lc}
P_G(k)^2\ \ge\ P_G(k-1)\,P_G(k+1)
\end{equation}
for every graph $G$ and every positive integer $k$ (see \cite[Conjecture 1.1]{Fad} and \cite[Conjecture 1]{ZD}).
Seymour \cite{Seymour} disproved this in 1997: for $k=6$ the inequality fails for certain graphs with $6n$ vertices, if $n$
is large. These graphs are dense and have chromatic number $3$. In the other direction, \eqref{eq:lc} holds for all
$k\ge C\Delta(G)+1$, where $\Delta(G)$ is the maximum degree and $C<10$ is a constant \cite[Theorem 1.3]{Fad}, and for all
$k\ge|V(G)|-1$ \cite[Theorem 1]{ZD}. (That the coefficients of the chromatic polynomial are log-concave, which Huh
\cite{Huh} proved, is a different statement.)

For $k\le2$ the inequality is true for a trivial reason: $P_G(k-1)=0$, unless $k=2$ and $G$ has no edges, and then
$P_G(q)=q^{|V(G)|}$. We show that it can fail for every larger $k$, and that three colors are enough for the graphs.

For large $k$ failures were known. Fadnavis \cite[Section 3]{Fad} joined Seymour's graphs with complete graphs and obtained failures of
\eqref{eq:lc} at arbitrarily large $k$. With a fixed complete graph on $k-6$ vertices and large graphs of Seymour the same
construction gives a failure at every $k\ge6$, because the join multiplies the quotient $P(k-1)P(k+1)/P(k)^2$ only by a factor larger than $\frac67$. But the chromatic number of these
graphs is $k-3$. For $k=3$, $4$ and $5$ failures were found shortly before this paper, see below. New here are planar graphs for $k=4$ and, for
every $k\ge5$, graphs of chromatic number $3$.

\begin{theorem}\label{thm:main}
For every integer $k\ge3$ there is a graph $G$ with $\chi(G)\le3$ and
\begin{equation}\label{eq:fail}
P_G(k)^2\ <\ P_G(k-1)\,P_G(k+1).
\end{equation}
More precisely:
\begin{enumerate}
\item[\textup{(a)}] For $k=3$ there is such a graph that is bipartite, with $880$ vertices and maximum degree at most $4$.
\item[\textup{(b)}] For $k=4$ the triangulated cylinder $T_7$ of Section~\textup{\ref{sec:planar}} is such a graph. It is planar and
has $63$ vertices and maximum degree $6$.
\item[\textup{(c)}] For every $k\ge5$ infinitely many of the graphs $S(a,b)$ of Section~\textup{\ref{sec:sun}} are such graphs. They
have chromatic number $3$.
\end{enumerate}
\end{theorem}

Parts (a) and (b) rest on finite computations with exact integers and fractions (Section~\ref{sec:computations}), and part (c)
has a proof without computation. Part (a) is an existence proof. We do not know an explicit bipartite graph with \eqref{eq:fail}. Part (b) is only a short
step away from known results on the triangular lattice (Section~\ref{sec:planar}), and the graphs in part (c) are Seymour's
graphs with two class sizes instead of one.

\subsection*{Results found shortly before}
The first version of this paper was written without knowledge of the repository \cite{Sniper} of the GitHub user FlareZ123. It contains the
following results, all from 12 December 2026. For every $g$ there is a connected bipartite graph with maximum degree at most $4$ and girth at least
$g$ that satisfies \eqref{eq:fail} for $k=3$. The method is the same as in Section~\ref{sec:bipartite}: the lower bound of Csikv\'ari and Lin for
$P(4)$, and the mean of $P(3)$ over random bipartite graphs with vertices of degree $3$ and $4$, which is bounded there with a computer. Without the
condition on the girth at most $56{,}000$ vertices are needed. A connected graph with $68$ vertices and chromatic number $3$ satisfies \eqref{eq:fail}
for $k=4$, and joins of such graphs with complete graphs do so for every larger $k$. For the numbers of partitions in
Section~\ref{sec:copies} the corresponding inequalities fail as well. Finally, \eqref{eq:lc} holds for all $k$ if $G$ is bipartite with maximum degree at most
$3$. (We have read these texts, but we have not repeated their computations.) So the failures at $k=3$, $4$ and $5$ and the bipartite graphs in
Corollary~\ref{cor:brw} with $D=4$ were found there first. What remains new here are the planar graphs and with them the answer to Question 6.4 below, the
graphs of chromatic number $3$ for every $k\ge5$, and for $k=3$ the exact mean and the number $880$.

\subsection*{Bounds in terms of the chromatic number}
Fadnavis \cite[Section 4]{Fad} notes that \eqref{eq:lc} might hold for all $k>C\chi(G)$ with a constant $C$, expects that this is
not true, and asks for graphs of bounded chromatic number for which \eqref{eq:lc} fails for bigger and bigger $k$. By
Theorem~\ref{thm:main}(c) there are such graphs with chromatic number $3$, so there is no such $C$. Zhang and Dong
\cite[Problem 7]{ZD} ask for which graphs \eqref{eq:lc} holds for every $k$ from $\chi(G)+1$ to $|V(G)|-2$. By (a) and (b) the class of
these graphs does not contain all bipartite graphs, nor all planar graphs. In both cases \eqref{eq:lc} already fails at $k=\chi(G)+1$, the
first value of $k$ for which it is not trivial.

All our statements are about integers $k$. For real arguments, the subject of \cite[Problem 6]{ZD}, much smaller examples are known. The cycle
with six vertices, which is planar and bipartite, violates the inequality at $9/4$ \cite{Lumina}. Eriksson \cite{Eriksson} treats cycles,
complete bipartite graphs and other classes.

\subsection*{Partitions into independent sets}
Let $a_j(G)$ be the number of partitions of $V(G)$ into $j$ nonempty independent sets. (Section~\ref{sec:copies} compares $a_j(G)$ with $P_G(j)$.) Then
$P_G(q)=\sum_j a_j(G)\,q(q-1)\cdots(q-j+1)$, and $\sigma(G,x)=\sum_j a_j(G)\,x^j$ is the \emph{$\sigma$-polynomial} of $G$. Brenti, Royle and
Wagner \cite{BRW} call $G$ \emph{$\sigma$-unreal} if $\sigma(G,x)$ has a zero that is not real. Such graphs are rare
among small graphs: of the connected graphs with at most $9$ vertices only $44$ are $\sigma$-unreal, two with $8$ and $42$ with $9$ vertices
\cite[Table 1]{BRW}. From their data it seemed that a low edge density implies that all zeros are real, and they asked the
following \cite[Questions 6.2, 6.3 and 6.4]{BRW}.
\begin{itemize}
\item[6.2.] Is there a constant $c>0$ such that for all large $n$ every $\sigma$-unreal graph with $n$ vertices has edge density
greater than $c$?
\item[6.3.] Are there for every $D$ only finitely many $\sigma$-unreal graphs with maximum degree $D$?
\item[6.4.] Are there for every surface $M$ only finitely many $\sigma$-unreal graphs that can be embedded in $M$?
\end{itemize}

\begin{corollary}\label{cor:brw}
The answer to Questions 6.3 and 6.4 is no. There are infinitely many planar $\sigma$-unreal graphs with maximum degree $6$, and for every
$D\ge4$ there are infinitely many bipartite $\sigma$-unreal graphs with maximum degree $D$. For these graphs the sequence
$a_1(G),a_2(G),\dots$ is not log-concave.
\end{corollary}

The planar graphs can be chosen connected (Proposition~\ref{prop:chain}), so both answers are also no for connected graphs. The bipartite graphs of maximum
degree $4$ were found first in \cite{Sniper}.

Question 6.2 was answered by Zhao, Liu and Li \cite{ZLL} in 2003, and this answer is also no. The $\sigma$-polynomial of a join is the product of the two
$\sigma$-polynomials. So the join of one $\sigma$-unreal graph with an independent set of $m$ vertices is $\sigma$-unreal, and its density tends to
$0$ as $m$ grows (see \cite[Section 3.5]{Zhao}). These graphs do not settle 6.3 or 6.4: their maximum degree is at least $m$, and they contain the
complete bipartite graph $K_{3,m}$, which can be embedded in a given surface only for finitely many $m$.

For 6.3 an answer was within reach since 1997. Take $t$ disjoint copies of a fixed graph $G$ with $P_G(6)^2<P_G(5)P_G(7)$,
which exists by Seymour's theorem, and let $t$ grow. The maximum degree stays the same, the density tends to $0$, and by
Lemma~\ref{lem:copies} below, with $H=G$, these graphs are $\sigma$-unreal for all large $t$. What Corollary~\ref{cor:brw} adds is the answer to 6.4,
and for the small maximum degree $4$ in the answer to 6.3 see \cite{Sniper}.

Brenti asked whether the sequence $a_1(G),a_2(G),\dots$ is log-concave for every graph $G$ (see the end of \cite{BE}) and later stated this as a
conjecture \cite[Conjecture 3.11]{Brenti94}, which we quote from \cite{MN}. According to Erey's thesis \cite[Conjecture 2.3.8]{Erey}, Read and Tutte mentioned a stronger form of the question already in 1988. By the argument with disjoint copies Seymour's theorem already implies that it is false.
According to the review of \cite{Seymour} in zbMATH, his theorem says that the quotient $P(6)^2/(P(5)P(7))$ can be arbitrarily small, and it disproves several
other conjectures of Brenti as well. So we regard this consequence as his. What we add is that planar graphs of maximum degree $6$ are counterexamples too, and by \cite{Sniper} so are
bipartite graphs of maximum degree $4$. The graph $T_8$ in Section~\ref{sec:planar} is a planar one with $72$ vertices. M\o ller and Nord \cite[Question 2.44]{MN} asked the same
question for simplicial complexes. There Newton \cite{Newton} and Schubr \cite{Schubr} found counterexamples in every dimension at least $2$, and
Newton also for the values of the corresponding chromatic polynomials. Their constructions do not cover graphs.

\section{From colorings to partitions}\label{sec:copies}

Let $F$ be a graph and $j\ge1$. The number $j!\,a_j(F)$ counts the colorings of $F$ with $j$ colors in which every color occurs. There
are $P_F(j-1)$ colorings that avoid a given color, so
\begin{equation}\label{eq:surj}
P_F(j)-j\,P_F(j-1)\ \le\ j!\,a_j(F)\ \le\ P_F(j).
\end{equation}

\begin{lemma}\label{lem:copies}
Let $G$ satisfy \eqref{eq:fail} for some $k$, and let $H$ be a graph with $\chi(H)\le k-1$. For all sufficiently large $t$ the disjoint
union $F$ of $H$ and $t$ copies of $G$ satisfies $a_k(F)^2<a_{k-1}(F)\,a_{k+1}(F)$, and $\sigma(F,x)$ has a zero that is not real.
\end{lemma}

\begin{proof}
By \eqref{eq:fail} we have $P_G(k-1)>0$, and hence $P_G(j)>0$ for every $j\ge k-1$. Moreover $P_G(j-1)<P_G(j)$ for these $j$: if there is a
coloring with $j-1$ colors, then we can give one vertex the $j$-th color instead. Since $P_F(j)=P_G(j)^tP_H(j)$, the quotient $P_F(j-1)/P_F(j)$
tends to $0$ as $t\to\infty$, for every $j\ge k-1$, and by \eqref{eq:surj} the quotient $j!\,a_j(F)/P_F(j)$ tends to $1$. So for all large $t$
\begin{gather*}
\frac{a_{k-1}(F)\,a_{k+1}(F)}{a_k(F)^2}\ \ge\ c\,\Bigl(\frac{P_G(k-1)P_G(k+1)}{P_G(k)^2}\Bigr)^{t}\quad\text{with}\\
c=\frac{k}{2(k+1)}\cdot\frac{P_H(k-1)P_H(k+1)}{P_H(k)^2}>0,
\end{gather*}
and by \eqref{eq:fail} the right side of the first line tends to infinity. If a polynomial with nonnegative coefficients has only real zeros, then its
coefficients form a log-concave sequence, by Newton's inequalities. So $\sigma(F,x)$ has a zero that is not real.
\end{proof}

\section{Planar graphs}\label{sec:planar}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95]
  \begin{scope}
    \foreach \x in {0,1,2} {
      \foreach \y in {0,1,2,3,4,5,6,7,8} {
        \draw ({40*\y+20*\x}:{0.9+0.6*\x}) -- ({40*\y+40+20*\x}:{0.9+0.6*\x});
      }
    }
    \foreach \x in {0,1} {
      \foreach \y in {0,1,2,3,4,5,6,7,8} {
        \draw ({40*\y+20*\x}:{0.9+0.6*\x}) -- ({40*\y+20*\x+20}:{1.5+0.6*\x});
        \draw ({40*\y+20*\x}:{0.9+0.6*\x}) -- ({40*\y+20*\x-20}:{1.5+0.6*\x});
      }
    }
    \foreach \x in {0,1,2} {
      \foreach \y in {0,1,2,3,4,5,6,7,8} {
        \fill ({40*\y+20*\x}:{0.9+0.6*\x}) circle (1.6pt);
      }
    }
  \end{scope}
  \begin{scope}[xshift=6.6cm]
    \node[circle,draw,inner sep=1.5pt] (b1) at (90:1) {$B_1$};
    \node[circle,draw,inner sep=1.5pt] (b2) at (210:1) {$B_2$};
    \node[circle,draw,inner sep=1.5pt] (b3) at (330:1) {$B_3$};
    \node[circle,draw,inner sep=1.5pt] (a1) at (270:2) {$A_1$};
    \node[circle,draw,inner sep=1.5pt] (a2) at (30:2) {$A_2$};
    \node[circle,draw,inner sep=1.5pt] (a3) at (150:2) {$A_3$};
    \draw (b1)--(b2)--(b3)--(b1) (a1)--(b2) (a1)--(b3) (a2)--(b1) (a2)--(b3) (a3)--(b1) (a3)--(b2);
  \end{scope}
\end{tikzpicture}
\caption{Left: the planar graph $T_3$. Right: the $3$-sun. In the graph $S(a,b)$ of Section~\ref{sec:sun} every $A_i$ stands for $a$
vertices and every $B_i$ for $b$ vertices without edges between them, and a line stands for all edges between two of these sets.}
\label{fig:graphs}
\end{figure}

For $R\ge2$ let $T_R$ be the graph with the vertices $(r,c)$, where $r\in\{0,\dots,R-1\}$ and $c\in\mathbb Z/9\mathbb Z$, in which $(r,c)$ is
adjacent to $(r,c+1)$ and, if $r+1<R$, to $(r+1,c)$ and $(r+1,c-1)$. We draw it with one ring of nine vertices for every $r$, one ring
around the other (Figure~\ref{fig:graphs}, left). So $T_R$ is planar. It has $9R$ vertices and $27R-18$ edges, the vertices of the first and of the last ring have degree $4$, and
all others have degree $6$.

The map $(r,c)\mapsto c-r$ modulo $3$ is a proper coloring with three colors. There are only the six colorings that arise from it by
renaming the colors, because in a coloring with three colors the colors of one triangle determine those of every triangle that shares an
edge with it, and so on. Hence $P_{T_R}(3)=6$.

\begin{proposition}[by computation]\label{prop:tubes}
The values of $P_{T_R}$ for $R=7$ and $R=8$ are those in Table~\textup{\ref{tab:tubes}}. In particular $T_7$ and $T_8$ satisfy \eqref{eq:fail} for $k=4$.
\end{proposition}

\begin{table}[ht]
\caption{Two triangulated cylinders, with $63$ and $72$ vertices. In both cases $P(3)=6$. The last column is $P(3)P(5)/P(4)^2$, rounded.}
\label{tab:tubes}
\centering\small
\begin{tabular}{crrc}
\toprule
 & \multicolumn{1}{c}{$P(4)$} & \multicolumn{1}{c}{$P(5)$} & quotient\\
\midrule
$T_7$ & 4607215512576 & 3559842014097289804069740 & 1.0062\\
$T_8$ & 153689005667328 & 5572530557509663537741260780 & 1.4155\\
\bottomrule
\end{tabular}
\end{table}

This proves Theorem~\ref{thm:main}(b). For $T_8$ also the partition numbers violate log-concavity: $a_3=1$ and
\[
a_4=6403708569471,\qquad a_5=46437754645907459105941035>a_4^2 .
\]
With $T_8$ we get connected examples for Question 6.4 without a passage to large $t$.

\begin{proposition}\label{prop:chain}
Let $t\ge1$. Take $t$ copies of $T_8$ and join each copy to the next one by an edge between two vertices of degree $4$, so that every
vertex is used at most once. The result $F$ is a connected planar graph with $72t$ vertices and maximum degree $6$, and
$a_4(F)^2<a_3(F)\,a_5(F)$. So $F$ is $\sigma$-unreal.
\end{proposition}

\begin{proof}
Write $T=T_8$. An edge that joins two disjoint graphs multiplies the number of colorings with $q$ colors by $(q-1)/q$. So
$P_F(q)=P_T(q)^t\,((q-1)/q)^{t-1}$. By \eqref{eq:surj} and since $P_F(2)=0$,
\[
3!\,a_3(F)=P_F(3),\quad 4!\,a_4(F)\le P_F(4),\quad 5!\,a_5(F)\ge P_F(5)\Bigl(1-\frac{5P_F(4)}{P_F(5)}\Bigr).
\]
Here $P_F(4)/P_F(5)\le P_T(4)/P_T(5)<10^{-13}$. Let $\rho=P_T(3)P_T(5)/P_T(4)^2$. By Table~\ref{tab:tubes} we have $\rho>1.41$. Since
$\frac23\cdot\frac45=\frac{128}{135}\cdot\bigl(\frac34\bigr)^2$ and $\frac{128}{135}\rho>1$,
\begin{align*}
\frac{a_3(F)\,a_5(F)}{a_4(F)^2}\ &\ge\ \frac{4!^2}{3!\,5!}\;\rho^{t}\Bigl(\frac{128}{135}\Bigr)^{t-1}\bigl(1-10^{-12}\bigr)\\
&\ge\ \frac45\cdot1.41\cdot\bigl(1-10^{-12}\bigr)\ >\ 1.\qedhere
\end{align*}
\end{proof}

\subsection*{The triangular lattice}
The graphs $T_R$ are pieces of the triangular lattice, and its colorings are a classical subject of statistical physics. Let $W(q)$ be the
limit of $P(q)^{1/n}$ for larger and larger pieces with $n$ vertices. Then $W(3)=1$, and Baxter \cite{Baxter} found $W(q)$ for $q\ge4$. Shrock and Tsai
\cite[Table II]{ST} list the values $W(4)=1.46100$ and $W(5)=2.26411$.
Since $W(4)^2<2.135<W(3)W(5)$, one expects \eqref{eq:fail} for $k=4$ on all large pieces that have a coloring with three colors. In the physics papers that we have seen this consequence is not mentioned, but it needs nothing more than that table. What we add
is the connection with the conjecture and with the questions above, and graphs that are small enough for an exact count.

\section{Bipartite graphs}\label{sec:bipartite}

The proof of Theorem~\ref{thm:main}(a) compares a lower bound for $P(4)$, which holds for every bipartite graph, with the mean of $P(3)$ over a
class of random bipartite graphs.

\begin{lemma}[Csikv\'ari and Lin {\cite[Theorem 1.1 and Corollary 1.2]{CL}}]\label{lem:cl}
Let $G$ be a bipartite graph with $n$ vertices and $\ell$ edges. Then $P_G(q)\ge q^n(1-1/q)^\ell$ for every integer $q\ge2$.
\end{lemma}

\begin{proof}
We repeat their short proof. Let $X$ and $Y$ be the classes of $G$, and let $u\in X$ and $v\in Y$ be not adjacent. We show that at most $P_G(q)/q$ of
the colorings $f$ of $G$ have $f(u)=f(v)$. Then the edge $uv$ can be added at the cost of a factor of at least $1-1/q$, and the lemma follows by
adding the edges between $X$ and $Y$ one by one to a graph without edges.

Let $i\ne j$ be two colors, and let $f$ be a coloring with $f(u)=f(v)=i$. Let $K$ be the component of $v$ in the subgraph induced by the vertices
of the colors $i$ and $j$. Along the edges of $K$ the colors $i$ and $j$ alternate, and so do $X$ and $Y$. Since $v\in Y$ has color $i$, all vertices of $K$ in $X$ have color $j$. So $u$ is not in $K$. If we exchange $i$ and $j$ on
$K$, we get a coloring with $f(u)=i$ and $f(v)=j$. The same exchange leads back, so different colorings $f$ give different results. Hence there are at least
as many colorings with $f(u)=i$ and $f(v)=j$ as with $f(u)=f(v)=i$. This holds for each of the $q-1$ colors $j\ne i$, so at most the $q$-th part of
the colorings with $f(u)=i$ has $f(v)=i$. Now sum over $i$.
\end{proof}

Let $N\ge1$ and $M=7N$. Let $X$ and $Y$ be two sets of $2N$ vertices. In each of them $N$ vertices have three \emph{ends} and $N$ vertices have
four ends, so $X$ and $Y$ have $M$ ends each. A \emph{matching} is a bijection $\beta$ from the ends of $X$ to the ends of $Y$. It defines a
bipartite graph $G_\beta$ with the classes $X$ and $Y$, in which $u\in X$ and $v\in Y$ are adjacent if $\beta$ maps some end of $u$ to an end of $v$.
The graph has $4N$ vertices, at most $M$ edges and maximum degree at most $4$. Let $E_N$ be the mean of $P_{G_\beta}(3)$ over all $M!$ matchings.

For $A=(A_1,A_2,A_3)$ with $A_1+A_2+A_3=M$ let $\lambda_A$ and $\mu_A$ be the coefficients of $x_1^{A_1}x_2^{A_2}x_3^{A_3}$ in
\begin{gather*}
\bigl[(x_1^3+x_2^3+x_3^3)(x_1^4+x_2^4+x_3^4)\bigr]^N\quad\text{and}\\
\Bigl[\prod_{d\in\{3,4\}}\bigl((x_2+x_3)^d+(x_1+x_3)^d+(x_1+x_2)^d\bigr)\Bigr]^N .
\end{gather*}

\begin{lemma}\label{lem:mean}
$\displaystyle E_N=\sum_A \lambda_A\,\mu_A\,\frac{A_1!\,A_2!\,A_3!}{M!}$.
\end{lemma}

\begin{proof}
Color the vertices of $X$ with the colors $1,2,3$, and give every end the color of its vertex. There are $\lambda_A$ colorings for which
$A_c$ ends have color $c$, for $c=1,2,3$. Fix one of them and let $\beta$ be random. Every end of $Y$ receives the color of the end of $X$ that is mapped
to it, and all $M!/(A_1!A_2!A_3!)$ ways to give $A_c$ ends of $Y$ the color $c$ are equally likely. A coloring of $Y$ completes the given one to a
proper coloring of $G_\beta$ if and only if no vertex of $Y$ has a color that one of its ends has received. A vertex of $Y$ with $d$ ends and the color $1$ allows the
received colors $2$ and $3$ at its ends. This is the summand $(x_2+x_3)^d$, and it is similar for the colors $2$ and $3$. So $\mu_A$ is the number of pairs that consist
of a way to distribute the received colors, with $A_c$ ends of color $c$, and a coloring of $Y$ that fits it. Hence the mean number of
colorings of $Y$ that complete the given one is $\mu_A$ divided by $M!/(A_1!A_2!A_3!)$.
\end{proof}

\begin{proposition}[by computation]\label{prop:mean}
If $N=220$, then $E_N^2<2\,(2187/64)^N$.
\end{proposition}

The number $E_{220}$ is a fraction whose numerator has $1090$ digits. It is $6.703\ldots\cdot10^{168}$, and the square root of the right side is
$7.146\ldots\cdot10^{168}$.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}(a)}]
Let $N=220$. Some matching $\beta$ has $P_{G_\beta}(3)\le E_N$. The graph $G=G_\beta$ is bipartite with $880$ vertices, at most $7N$ edges and maximum
degree at most $4$. It has $P_G(2)\ge2$, and by Lemma~\ref{lem:cl}
\[
P_G(4)\ \ge\ 4^{4N}\Bigl(\frac34\Bigr)^{7N}=\Bigl(\frac{3^7}{4^3}\Bigr)^N=\Bigl(\frac{2187}{64}\Bigr)^N .
\]
So $P_G(3)^2\le E_N^2<2\,(2187/64)^N\le P_G(2)\,P_G(4)$.
\end{proof}

\subsection*{Remarks}
The proof works for every matching $\beta$ with
\[
P_{G_\beta}(3)^2<2\,(2187/64)^N ,
\]
and by Markov's inequality the share of the other matchings is at most
$E_N/\sqrt{2(2187/64)^N}$. This bound is $0.938$ for $N=220$, $0.288$ for $N=300$ and $0.063$ for $N=400$ (rounded up). So for $N=400$ more than nine
of ten matchings give an example. Numerically $E_N^{1/N}$ tends to $5.751$, while $\sqrt{2187/64}=5.845\ldots$, so one expects that the bound tends to $0$.

The mixture of two degrees matters for this argument. For random bipartite graphs in which all degrees are $3$, or all are $4$, let $w_3$ and $w_4$ be the growth
rates per vertex of the mean number of colorings with three colors and of the bound of Lemma~\ref{lem:cl} for four colors. One would need $w_3^2<w_4$, but
numerically $w_3^2$ and $w_4$ are $2.667$ and $2.598$ for degree $3$, and $2.2553$ and $2.25$ for degree $4$.

\section{Blow-ups of the \texorpdfstring{$3$}{3}-sun}\label{sec:sun}

For $a,b\ge1$ let $S(a,b)$ be the graph whose vertex set consists of three sets $A_1,A_2,A_3$ with $a$ vertices each and three sets
$B_1,B_2,B_3$ with $b$ vertices each. For $i\ne j$ all edges between $B_i$ and $B_j$ and all edges between $A_i$ and $B_j$ are there, and there are no
other edges (Figure~\ref{fig:graphs}, right). The graph contains triangles, and the three sets $A_i\cup B_i$ are independent. So its chromatic number is $3$. For $a=b$ these are Seymour's
graphs, see \cite[Theorem 1.2]{Fad}.

For $q\ge3$ let $\Gamma_q$ be the set of all integer vectors $(u;x_1,x_2,x_3)$ with $u\ge0$, $x_1,x_2,x_3\ge1$ and $u+x_1+x_2+x_3=q$. Let
\[
f(u;x_1,x_2,x_3)=\sum_{i=1}^3\bigl(b\log x_i+a\log(u+x_i)\bigr)\qquad\text{and}\qquad g_q=\max_{\Gamma_q}f .
\]

\begin{lemma}\label{lem:growth}
For all $t\ge1$ and $q\ge3$ we have $e^{t g_q}\le P_{S(ta,tb)}(q)\le 14^q\,e^{t g_q}$.
\end{lemma}

\begin{proof}
For $(u;x_1,x_2,x_3)\in\Gamma_q$ reserve $u$ colors for the sets $A_1,A_2,A_3$ together and $x_i$ colors for $A_i$ and $B_i$. Color each vertex of $B_i$ with
one of $x_i$ colors and each vertex of $A_i$ with one of $u+x_i$ colors. All these colorings are proper, and there are $e^{t f(u;x_1,x_2,x_3)}$
of them. This is the lower bound.

In a proper coloring the sets among $A_1,\dots,B_3$ on which a given color occurs are all among $A_1,A_2,A_3$ or all among $A_i,B_i$ for one $i$. So there
are $8+2\cdot3=14$ possibilities for a color, if we count the case that it does not occur, and at most $14^q$ for all colors together. Fix the
possibility for each color, such that every set has a color. Let $x_i$ be the number of colors that occur on $B_i$, and $u$ the number of the others. Then $(u;x_1,x_2,x_3)\in\Gamma_q$, at most $u+x_i$ colors
occur on $A_i$, and so there are at most $e^{t f(u;x_1,x_2,x_3)}$ colorings of this kind.
\end{proof}

\begin{theorem}\label{thm:sun}
Let $m,d\ge1$ be integers, $s=m+d$ and $k=3m+d+1$. Suppose that the integers $a,b\ge1$ satisfy
\begin{equation}\label{eq:cond}
2a\log\frac{s+1}{s}\ <\ b\log\frac{m+1}{m}\ <\ 2a\log\frac{s}{s-1}.
\end{equation}
Then $2g_k<g_{k-1}+g_{k+1}$, and $S(ta,tb)$ satisfies \eqref{eq:fail} for all sufficiently large $t$.
\end{theorem}

Here $s\ge2$. For every $m$ and $d$ there are $a$ and $b$ with \eqref{eq:cond}, because $\log\frac{s+1}{s}<\log\frac{s}{s-1}$ and there is a rational number $b/a$
between the two bounds. Every $k\ge5$ has the form $3m+d+1$, for example with $m=1$. So Theorem~\ref{thm:sun} implies Theorem~\ref{thm:main}(c).

\begin{proof}
The second claim follows from the first by Lemma~\ref{lem:growth}: if $t(g_{k-1}+g_{k+1}-2g_k)>2k\log14$, then for $P=P_{S(ta,tb)}$
\[
P(k)^2\ \le\ 14^{2k}e^{2tg_k}\ <\ e^{t(g_{k-1}+g_{k+1})}\ \le\ P(k-1)\,P(k+1).
\]
For the first claim let
\[
D_1=b\log\tfrac{m+1}{m}-2a\log\tfrac{s+1}{s}>0,\qquad D_2=2a\log\tfrac{s}{s-1}-b\log\tfrac{m+1}{m}>0 .
\]
The vectors $(d;m,m,m)\in\Gamma_{k-1}$ and $(d-1;m+1,m+1,m+1)\in\Gamma_{k+1}$ show that $g_{k-1}\ge3b\log m+3a\log s$ and
$g_{k+1}\ge3b\log(m+1)+3a\log s$. So $\frac12(g_{k-1}+g_{k+1})\ge Q$ with
\[
Q=\tfrac32\,b\log\bigl(m(m+1)\bigr)+3a\log s .
\]
We show that $f(u;x_1,x_2,x_3)<Q$ for every vector in $\Gamma_k$. For fixed $u$ the function $x\mapsto b\log x+a\log(u+x)$ is concave.

\emph{Let $u=d$.} Then $x_1+x_2+x_3=3m+1$. By concavity $f$ is largest for $\{x_1,x_2,x_3\}=\{m,m,m+1\}$, where it is $b\log(m^2(m+1))+a\log(s^2(s+1))=Q-\frac12D_1$.

\emph{Let $u=d-1$.} Then $x_1+x_2+x_3=3m+2$. By concavity $f$ is largest for $\{x_1,x_2,x_3\}=\{m,m+1,m+1\}$, where it is $b\log(m(m+1)^2)+a\log((s-1)s^2)=Q-\frac12D_2$.

\emph{Let $u\ge d+1$ or $u\le d-2$.} By concavity
\[
f(u;x_1,x_2,x_3)\ \le\ K(u):=3b\log\frac{k-u}{3}+3a\log\frac{k+2u}{3},
\]
where the arguments are the means of the $x_i$ and of the $u+x_i$. We consider $K$ for all real $u$ with $0\le u<k$. It is concave there. At $u=d+1$ the two arguments are
$m$ and $s+1$, so $K(d+1)=Q-\frac32D_1$, and
\[
K'(d+1)=-\frac bm+\frac{2a}{s+1}<-b\log\frac{m+1}{m}+2a\log\frac{s+1}{s}=-D_1<0,
\]
because $\frac1{y+1}<\log\frac{y+1}{y}<\frac1y$ for all $y>0$. So $K$ is decreasing from $d+1$ on, and $K(u)\le K(d+1)<Q$ for all $u\ge d+1$.
If $d\ge2$, then at $u=d-2$ the two arguments are $m+1$ and $s-1$, so $K(d-2)=Q-\frac32D_2$, and by the same inequalities, with $y=m$ and with $y=s-1$,
\[
K'(d-2)=-\frac b{m+1}+\frac{2a}{s-1}>-b\log\frac{m+1}{m}+2a\log\frac{s}{s-1}=D_2>0 .
\]
So $K$ is increasing up to $d-2$, and $K(u)\le K(d-2)<Q$ for $0\le u\le d-2$.
\end{proof}

For Seymour's graphs, where $a=b$, both inequalities in \eqref{eq:cond} are true if $d=m+1$ and $s=2m+1$, because then each of them is equivalent to $4m(m+1)<(2m+1)^2$. So for every
$m\ge1$ the graphs $S(n,n)$ satisfy \eqref{eq:fail} at $k=4m+2$, if $n$ is large. The case $m=1$ is Seymour's theorem.

Table~\ref{tab:suns} shows for small $k$ the smallest graphs $S(a,b)$ with \eqref{eq:fail}. The values of $P_{S(a,b)}$ come from the formula
\[
P_{S(a,b)}(q)=\sum_{(u;x_1,x_2,x_3)\in\Gamma_q}\frac{q!}{u!\,x_1!\,x_2!\,x_3!}\prod_{i=1}^3\operatorname{sur}(b,x_i)\,(u+x_i)^a,
\]
in which $x_i$ is the number of colors that occur on $B_i$ and $\operatorname{sur}(b,x)$ is the number of maps from $b$ vertices onto $x$ colors.

\begin{table}[ht]
\caption{The smallest numbers $3(a+b)$ of vertices for which $S(a,b)$ satisfies \eqref{eq:fail}. The last column is $P(k-1)P(k+1)/P(k)^2$, rounded.}
\label{tab:suns}
\centering
\begin{tabular}{cccrc}
\toprule
$k$ & $a$ & $b$ & vertices & quotient\\
\midrule
5 & 12 & 19 & 93 & 1.1481\\
6 & 28 & 28 & 168 & 1.0671\\
7 & 51 & 37 & 264 & 1.0366\\
8 & 28 & 50 & 234 & 1.0263\\
9 & 51 & 65 & 348 & 1.0089\\
\bottomrule
\end{tabular}
\end{table}

\section{Proof of Corollary~\ref{cor:brw}}

Let $G$ be the graph of Theorem~\ref{thm:main}(a), and let $H$ be a star with $D\ge4$ edges. By Lemma~\ref{lem:copies} with $k=3$ the disjoint union
of $H$ and $t$ copies of $G$ is $\sigma$-unreal for all large $t$, and its partition numbers are not log-concave. It is bipartite with maximum degree $D$. This answers
6.3. The edge density of a graph with $n$ vertices and maximum degree $D$ is at most $D/(n-1)$, so these graphs also give another answer to 6.2. The graphs of
Proposition~\ref{prop:chain} are planar, so they can be embedded in every surface. This answers 6.4.\qed

\section{Computations}\label{sec:computations}

The programs are ancillary files of this paper. They are written in Python and need no other packages. Every inequality that a proof takes from
them is checked with exact integers or fractions, and only the printed quotients are rounded. Each program takes less than a minute.

\begin{itemize}
\item \file{verify.py} builds $T_7$ and $T_8$, there called $T(9,7)$ and $T(9,8)$, from the definition, checks the degrees and, by Euler's formula, the planarity, and counts the partitions into $3$, $4$ and $5$
independent sets by adding one vertex after the other. It does the same count for two copies of $T_8$ joined by an edge. It computes $E_{220}$ by
Lemma~\ref{lem:mean} and compares the formula for $N=1$ with the mean over all $5040$ matchings. The coefficients $\lambda_A$ and $\mu_A$ are found one after
the other: if $F=p^N$, then $p\,x_1\partial F/\partial x_1=N\,F\,x_1\partial p/\partial x_1$, and this gives each coefficient of $F$ from earlier ones. The program also checks
Table~\ref{tab:suns}, the formula for $P_{S(a,b)}$ against a direct count for $a,b\le3$, and Lemma~\ref{lem:cl} for all graphs with classes of three
vertices. For all $m$ and $d$ with $k=3m+d+1\le24$ it takes the first pair $a,b$ with \eqref{eq:cond} and confirms $2g_k<g_{k-1}+g_{k+1}$ by trying all vectors.
\item \file{second\_check.py} has no code in common with it. It counts the colorings of $T_7$ and $T_8$ ring by ring, uses a formula with signs for $P_{S(a,b)}$, and finds the same value of
$E_{220}$ with the formula
\[
E_N=\frac{3^{M}}{243^{2N}\,M!}\sum_{h+i+j=M}(-1)^{i+j}\,2^{h}\,h!\,i!\,j!\;C(h,i,j)^2 .
\]
Here $C(h,i,j)$ is the coefficient of $s^hz^iw^j$ in the $N$-th power of
$(s^3+6szw+z^3+w^3)(s^4+12s^2zw+4sz^3+4sw^3+6z^2w^2)$. This is Lemma~\ref{lem:mean} in the coordinates $s=x_1+x_2+x_3$, $z=x_1+\omega x_2+\omega^2x_3$ and
$w=x_1+\omega^2x_2+\omega x_3$ with $\omega=e^{2\pi i/3}$, in which the map $x_c\mapsto s-x_c$ doubles $s$ and changes the signs of $z$ and $w$. Called with the arguments
$300$ and $400$ the program also gives the shares for these $N$ in Section~\ref{sec:bipartite}, which takes about two minutes.
\item \file{numbers.json} contains the numbers in full, among them $E_{220}$.
\end{itemize}

The proofs of Theorem~\ref{thm:main}(c), of Theorem~\ref{thm:sun} and of all lemmas use no computation. Theorem~\ref{thm:main}(a) rests on Proposition~\ref{prop:mean}, and
Theorem~\ref{thm:main}(b) and Proposition~\ref{prop:chain} rest on Proposition~\ref{prop:tubes}. The growth rates that we give as numerical in Sections~\ref{sec:bipartite}
and~\ref{sec:questions} were computed in floating point and are not used in any proof.

\section{Questions}\label{sec:questions}

\begin{question}
Are there infinitely many $\sigma$-unreal graphs with maximum degree $3$? No connected $3$-regular graph with $10$ to $16$ vertices is
$\sigma$-unreal \cite[Table 2]{BRW}. By a proof in \cite{Sniper} bipartite graphs of maximum degree $3$ satisfy \eqref{eq:lc} for all $k$.
\end{question}

\begin{question}
Is there a bipartite graph that satisfies \eqref{eq:fail} for some $k\ge4$? (If the maximum degree is at most $4$, then a proof in \cite{Sniper} excludes all
$k\ge6$.)
\end{question}

We looked at random bipartite graphs in which each class has vertices of two consecutive degrees. The average degree of each class took the values from $0.6k$ to
$1.8k$ in steps of $0.05k$, and the two classes may have different average degrees. Let $\ell_q$ be the logarithm of the growth rate per vertex of the mean number of
colorings with $q$ colors. It is a maximum over the shares of the $q$ colors, and these maxima were found by iteration from many starting points. Numerically
$2\ell_k-\ell_{k-1}-\ell_{k+1}$ was larger than $0.0024$ in all these cases for $4\le k\le8$, so this gave no sign of such a graph.

\begin{question}
What is the smallest number of vertices of a planar graph that satisfies \eqref{eq:fail} for $k=4$, and of a bipartite graph that satisfies it for $k=3$?
\end{question}

No graph with at most $10$ vertices satisfies \eqref{eq:fail} for any integer $k$, by an exhaustive computation of Tangle Network \cite{Tangle}. The
same source notes that the smallest of Seymour's graphs with \eqref{eq:fail} for $k=6$ has $168$ vertices, which agrees with Table~\ref{tab:suns}.

\subsection*{Acknowledgments}
The examples, the proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the contents.

\end{document}